\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\Db}{D^{\mathrm b}}

\newcommand{\Ch}{\operatorname{Ch}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\IG}{\operatorname{IG}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\IFl}{\operatorname{IFl}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Span}{\operatorname{span}}
\hypersetup{pdftitle={Gamma Conjecture II for complete symplectic flags},pdfauthor={Christopher D. Long}}
\title{Gamma Conjecture II for complete symplectic flags}
\author{Christopher D. Long}
\date{15 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Gamma Conjecture II for complete complex symplectic flags in every rank and for flags of isotropic subspaces of consecutive dimensions starting at one. At a projective bundle step we identify the asymptotic filtration inside each group of vertical eigenvalues with a translated filtration of the base. The proof combines a count of maximal line subbundles on a rational curve with a uniform growth estimate for the quantum connection. We compare the resulting exceptional basis with the collection of Samokhin and van der Kallen by mutations over the symplectic representation ring. For every symplectic partial flag we obtain an algebraic equivariant basis of classes. Realizing these classes by objects on arbitrary quotients remains open.
\end{abstract}

\section{Results and conventions}
Fix a symplectic vector space $\CC^{2n}$, $n\ge1$, and put
\[
 G=\Sp_{2n}(\CC),\qquad F_k=\IFl(1,\ldots,k;2n),\quad 1\le k\le n .
\]
Thus $F_n$ is the complete flag. Write $U_i$ for the tautological
subspaces, $U_0=0$, $x_i=(U_i/U_{i-1})^\vee$ and $r_i=n+1-i$.
Each map $F_i\to F_{i-1}$ chooses a line in $U_{i-1}^\perp/U_{i-1}$,
starting with $F_0$ a point. The projective bundle formula
\cite[Theorem 2.6]{Orl} gives the full exceptional collection
\begin{equation}\label{tower}
 \prod_{i=1}^k x_i^{a_i},\qquad 1-r_i\le a_i\le r_i ,
\end{equation}
in increasing order with $a_1$ varying fastest.

\begin{theorem}\label{gamma}
Each $F_k$ satisfies Gamma Conjecture II of Galkin, Golyshev and
Iritani \cite[Conjecture 4.6.1]{GGI}. At every tame point of the
large-radius big quantum germ and every admissible phase, the ordered
asymptotic classes are
\[
 \widehat\Gamma(TF_k)\Ch(E_i)
\]
for a full exceptional collection in $\Db(\mathrm{Coh}\,F_k)$ obtained
from \eqref{tower} by mutations and shifts. One can also start from
the collection of Samokhin and van der Kallen.
\end{theorem}

Here $\widehat\Gamma(V)=\prod_\nu\Gamma(1+\delta_\nu)$ for the Chern
roots $\delta_\nu$ and $\Ch=\sum_j(2\pi i)^j\operatorname{ch}_j$.
A tame point has pairwise distinct eigenvalues of quantum multiplication
by the Euler field. The germ is taken with nonzero Novikov coordinates
and chosen logarithms. We allow the homothetic charts specified in
Section~\ref{sec:step}. We use the inverse variable $t=1/z$. For
$\arg t=\theta$ the sector of normalization is centered at
$\arg z=\phi=-\theta-\pi/2$. Thus the heights in
\cite[\S\S4.2 and 4.5]{GGI} are
$\operatorname{Im}(e^{-i\phi}u)=\re(e^{i\theta}u)$, in decreasing
order. Admissibility means that these heights are distinct.

\paragraph{Related work.}
Galkin, Golyshev and Iritani proved the conjecture for projective
spaces and ordinary Grassmannians \cite[Theorems 1.3.1 and 1.3.2]{GGI}.
For equivariant Stokes bases see Tarasov and Varchenko
\cite[Theorem 7.1]{TV} and Cotti and Varchenko
\cite[Theorem 10.15]{CV} for projective spaces and
\cite[Theorem 9.19]{CVG} for Grassmannians. Chow proved Gamma
Conjecture I for flag varieties \cite[Theorem 1.3]{Chow}.
Hu, Ke, Li and Su give a strategy for Gamma II using global
Gamma-I and Galois translates \cite[Theorem 3.10]{HKLS}.
Our proof follows all exponential factors of the fiber and uses
big quantum parameters on the base.

The projective bundle decomposition of Iritani and Koto
\cite[Theorem 1.7]{IK} splits the quantum $D$-module formally after
a change of base. See also Hinault, Yu, Zhang and Zhang
\cite[Theorems 1.8 and 1.10]{HYZZ} on the uniqueness problem.
For vertical spectra of flag bundles see Cotti
\cite[Theorem 1.1]{Cotti}, and for an explicit Gamma II calculation
on a bundle over a quadric see X.~Li \cite[Theorem 1.1]{Li}.
The issue here is how the flat sections with specified Gamma classes
sit in the filtration by exponential growth. In Section~\ref{sec:step}
we first separate whole groups. The leading horizontal product then
determines a compact limit inside each group. A separate estimate
on an infinite ray passes the growth conditions to this limit.

\paragraph{Equivariant classes.}
Let $Z=G/P$ for any parabolic $P$, and put $A=R(G)$,
$B=H^*(BG,\CC)$, graded by complex codimension, and
$B_m=B/B_{>m}$. The characters of $G$ are self-dual and $B$ has
only even codimensions. Write $M_Z=K^G_0(Z)$ and
\[
 [v,w]_Z=\chi_G(Z,v^\vee w),\qquad
 \Ch=\sum_j(2\pi i)^j\operatorname{ch}_j^G .
\]
Use the induced form over the completion at the identity over $\CC$,
via $\Ch$. For equivariant indices we keep the equivariant variables
fixed in the divisor equation at $z=1$. In the equation at inverse
variable $t=1/z$ the variables of weight one are consequently divided
by $t$. Section~\ref{sec:analytic} gives the convention. The underlying tame point,
exponential factors and phase are ordinary.

Call the class $v$ labeling a normalized column by \eqref{cal}
its Gamma index. An exceptional basis of classes is a basis with
upper unitriangular Euler matrix. On classes we
allow signs and the operation
\[
 (v,w)\longmapsto(w,v-[v,w]_Z w)
\]
and its inverse. These are the effects, up to shifts, of right and
left mutations since duality acts trivially on $A$.

\begin{theorem}\label{main}
In the connected large-radius big quantum germ of any $Z$ as above,
take a tame point, lifted divisor logarithms and an admissible ray.
There are classes $v_i\in M_Z$ whose modified Chern characters give
the normalized equivariant Gamma indices modulo $B_{>m}$ for every
$m$, with compatible signs. The $v_i$ form an $A$-basis and
$([v_i,v_j]_Z)$ is upper unitriangular. In particular the ordinary
indices are an integral exceptional basis of classes.

On each $F_k$ the $v_i$ are obtained from the successive
projective bundle collection by equivariant mutations and signs.
For arbitrary $Z$, complete each gap in its tautological flag by
choosing lines successively, finishing the symplectic tail the same
way. At each step of rank $r$ replace a list $C$ by
\[
                 (\OO(a)\otimes\pi^*C)_{a\in I_r}
\]
in increasing order, where $I_r$ is the consecutive interval in
Section~\ref{sec:step}. The refined list belongs to the same equivariant mutation
orbit as the complete tower.
\end{theorem}

On $\IG(k,2n)$ one can stop refinement at $F_k$. This uses $k!$
copies of the base list. The word on the refinement can mix the
copies, so the assertion on the quotient concerns classes.

\begin{theorem}\label{orbit}
On each $F_k$ the classes of \eqref{tower} and of the collection
of Samokhin and van der Kallen \cite[Theorems 13.1, 14.5 and 14.7]{SVK}
are in one mutation orbit over $A$.
\end{theorem}
Use the reverse of the order by increasing length, breaking ties
lexicographically by the first reduced word in the numbering of
Section~\ref{sec:reorder}. The result compares classes. It gives no
isomorphism between specified complexes with the same class.
We prove Theorem~\ref{main} first. Its upward induction proves the
tower assertion of Theorem~\ref{gamma} even at coefficient order zero.
Sections~\ref{sec:reorder}--\ref{sec:induction} prove
Theorem~\ref{orbit} independently of quantum cohomology.

\paragraph{The two coefficient rings.}
Pullback from $Z$ to the complete flag has left inverse derived
pushforward since the fibers are towers of projective bundles.
On the complete flag, successive projective formulas give a free
$A$-module with the monomial basis of consecutive powers of the
dual lines. They also give a free $B$-module in cohomology with
the corresponding powers of the divisor classes starting at zero.
In $K$-theory use the Koszul resolution of the relative
diagonal, cut out by the map from the first tautological line into
the second universal quotient. It generates by $1,\OO(-1),\ldots,
\OO(1-r)$ over the base. Relative line cohomology gives triangular
independence and twisting gives any consecutive window. The same
argument on objects gives the projective exceptional collection
over a full collection on the base.

The map $A\to\widehat B$ is injective by restricting to the torus
and expanding exponentials at zero. It identifies the complex
completion with $\widehat B$ by the formal exponential and logarithm
in the torus coordinates and Weyl invariants (the identity is its
whole Weyl orbit). After this extension $\Ch$ is an isomorphism on
the complete flag by the projective bases and the ordinary Chern
character. On $Z$, surjectivity follows by equivariant
Riemann--Roch \cite[Theorem 3.1]{EG} applied to the projection, dividing upstairs by
the invertible modified relative Todd factor before pushing down.
More precisely for a smooth projection $p$ of relative dimension $h$
the formula after the cycle map reads
\[
 \Ch(Rp_*v)=(2\pi i)^{-h}p_*\big(\Ch(v)
                  \operatorname{Td}_{2\pi i}(T_p)\big),
\]
where the subscript scales Chern roots. The common Todd factor
from the base cancels. Apply the formula by continuity to the
completed modules, which are finite direct summands of free modules.
Injectivity follows by the split pullback. In particular $\Ch$
detects equality of algebraic classes on every $Z$. Ordinary
specialization gives the usual $K_0(Z)$ by the same split projection.

\section{The analytic flag with truncated coefficients}\label{sec:analytic}
Fix $m$, write $d=\dim Z$, and choose homogeneous $G$-equivariant
lifts $h_i$ of an ordinary basis of codimensions $d_i$. These
exist by evenness and give a free basis by Leray--Hirsch.
Include the unit and the fundamental divisors $H_i$,
the first Chern classes of the Pl\"ucker line bundles.
We write $q_i$ for the corresponding curve variables and $\tau$
for the remaining coordinates, called bulk coordinates. Thus a
curve class $\beta$ contributes $\prod q_i^{H_i\cdot\beta}$.
Use genus-zero primary equivariant quantum multiplication, with
the $\ell$ extra insertions of $\tau$ divided by $\ell!$.
For the equivariant associativity equations see
\cite[\S3, Theorem 3.1]{Giv}. The tangent bundles here are globally
generated. Equivariant integration gives a perfect pairing by
reduction modulo positive degrees and the graded basis.
Let $K$ count $d_i$ on the chosen basis, $K_B$ count coefficient
codimension and $\mu=K-d/2$. Subscript $[t]$ on a matrix
means multiplying coefficients of degree $j$ by $t^{-j}$.
The Euler field is
$E=c_1^G(TZ)+\sum_i(1-d_i)\tau_i h_i$.
Write $A(t)$ for the matrix of $E\star$ with this substitution and
$A_0$ for its ordinary part. We use
\begin{equation}\label{ode}
 y'=(-A(t)+\mu/t)y,\qquad
 \partial_{\tau_i} y=-t(h_i\star)_{[t]} y .
\end{equation}
For a divisor use the logarithmic derivative. Work on the finite
dimensional complex vector space of truncated coefficients.
In particular $A(t)=A_0+O(t^{-2})$.

\paragraph{Convergence and calibration.}
We use the ordinary generic semisimplicity and reconstruction
of \cite[Theorem 1.2, Propositions 3.1--3.3]{LLYZ},
with the estimate of \cite[Proposition 5.8]{ICon}.
On the semisimple locus the Euler eigenvalues are canonical
coordinates \cite[\S2.4]{GGI}, so tame points are dense. In the torus
coordinates of \cite[\S3.2]{LLYZ} choose a product of circles on which the cyclic
determinant of Proposition 3.2 never vanishes. This is possible
by making one monomial strictly dominant using generic weights
for the radii. The same reconstruction estimate applies uniformly
on this compact set. Indeed the inverse cyclic matrix at $q=0$
is uniformly bounded, and so is its deformation for small $q$
by polynomial small quantum multiplication. The initial bulk
matrices are bounded by their formula (3.4). These are all the
parameter-dependent bounds in Proposition 3.1. Multivariable
Cauchy now bounds each Taylor coefficient on a common polydisc.
Restricting to $G$ and changing to our polynomial lifts preserves
convergence after shrinking. In detail the change from torus Schubert lifts is homogeneous
and invertible at zero, so on a smaller polydisc it is bounded
with bounded inverse. Any induced divisor displacement enters
through $q_i\exp(\Delta_i)$. The invariant coefficients in torus
variables determine the $G$-equivariant coefficients by restriction.
This provides one neighborhood for all finite truncations.

Let $L=\sum H_i\log q_i$ and let $S$ be the fundamental
matrix with the classical divisor exponential removed on the right,
normalized to the identity at zero Novikov variables and zero bulk.
At zero bulk the radial recursions invert a positive integer plus a
nilpotent commutator, since cup divisors are nilpotent at finite
order. They converge by a geometric majorant, and the flat equations
give the extension in the other directions. In the following formula
$S$ uses the parameter connection at $1/t$ before the substitution.
Thus $S e^{-tL}$ is flat in the parameters at fixed $t$.
We follow the Gamma framing of \cite[Definition 2.9 and
Proposition 2.10]{IInt} with the pairing convention of
\cite[Lemma 3.4.6]{GGI}. For a completed class $v$ the calibration is
\begin{equation}\label{cal}
 y_v(t)=(2\pi)^{-d/2}t^{-K_B} S(q,\tau,1/t)
       t^{\mu+K_B}\left(e^{-c_1^G(TZ)\log t-L}
                 \widehat\Gamma_G(TZ)\Ch(v)\right).
\end{equation}
The grading operators on opposite sides of $S$ make the
map linear over $B_m$. To verify \eqref{ode}, first omit the outer
$t^{-K_B}$. With total grading $\mu+K_B$ the Euler equation is
the usual homogeneous one. Indeed for multiplication $C_i$ the
commutator with total grading is $d_i C_i-\partial_E C_i$ by the
dimension formula, where $\partial_E$ differentiates parameters.
Together with $\partial_i C_j=\partial_j C_i$ this gives flatness
with the $t$ equation. The normalization at zero satisfies that
equation directly. Conjugating back removes $K_B/t$ and effects
the substitution in \eqref{ode}. Here exponentials of
cohomology classes in the initial data always use cup product.
To check the ordinary normalization in \cite[Proposition 2.3.1
and \S4.5]{GGI}, set $m=0$ and the bulk to zero. Each positive
curve term in $S$ is divisible by $t$ by the divisor recursion.
Moreover $t^{-\mu}S(q,0,1/t)t^\mu$ has its term of class $\beta$
proportional to $t^{c_1\cdot\beta}$ by the same recursion and
grading. Thus at $q_i=1$ with zero logarithms both matrices are
regular and equal to the identity at $t=0$, as required for
uniqueness there. These specializations converge for small $t$
by the positive anticanonical degrees. The parameter equations
then give the stated normalization throughout the germ.

For the metric $g$ of equivariant integration,
\begin{equation}\label{rr}
 g_{[t]}(y_v(e^{\pi i}t),y_w(t))=\Ch([v,w]_Z).
\end{equation}
Restoring both coefficient gradings restores the total
grading calculation, since $e^{\pi i K_B}=1$. Flat transport
cancels by self-adjoint multiplication at opposite arguments.
For example the total powers of $t$ in integration give
$t^{K_B}$ on the output, since integration lowers codimension by $d$.
The half-turn dualizes $\Ch(v)$, and the Gamma reflection
identity with $e^{\pi i c_1}$ gives the modified Todd class by
$\Gamma(1-x)\Gamma(1+x)e^{\pi i x}=2\pi i x/(1-e^{-2\pi i x})$.
The factor $(2\pi)^{-d}e^{-\pi i d/2}$ accounts for integration,
so equivariant Riemann--Roch gives the identity after undoing
$t^{K_B}$. This is the pairing convention of \cite[Sections 2--4]{GGI}.

\paragraph{Growth and mutation.}
Use the lifted ray $\arg t=\theta$ and order by decreasing
$\re(e^{i\theta}u_i)$ for the eigenvalues of $A_0$. An index belongs
to the prefix above a cut $a$ if its solution is $O(e^{-as})$ for
$t=e^{i\theta}s$. For a separated cut this is a free submodule of
the expected rank, even with collisions on either side. Indeed
center the equation by $e^{as}$, prescribe the stable component at
$s_0$, integrate the stable equation forward and the unstable
equation backward from infinity. The kernels for the constant
splitting are bounded by $C e^{-\delta|s-w|}$ locally uniformly,
and the perturbation is $O(1/s_0)$, so this is a contraction on
bounded functions on the tail. It identifies the submodule with
the free stable data and gives holomorphic dependence including
at the boundary. Nested cuts inside the same gap give identical
spaces by dimension over $\CC$. Here and below a prefix means the span of an initial segment
of the ordered list. These spaces are locally constant
in the flat framing since short transport costs at most
$\exp(Cs\,\mathrm{length})$ and the margin absorbs this in either
direction. The same holds for short rotations of the ray by the $t$
equation. Changing homogeneous lifts of bulk classes makes no
difference. The displacement in fixed lifts has positive coefficient
degree, and after substitution it is $O(s^{-2})$.
Transport along this nilpotent segment in the flat bulk equations
is bounded with bounded inverse. A basis change itself after
substitution is likewise bounded.

At a tame point the normalized indices are the unique unitriangular
Euler basis respecting these prefixes, up to signs. Here are details
to ensure the ordinary Stokes argument
\cite[Proposition 2.5.1 and \S2.6]{GGI} extends to $B_m$. In an
ordinary orthonormal eigenbasis the $1/t$ term has zero diagonal by
skew adjointness. Remove it by $I+K'/t$ using the nonzero differences.
After centering at $u_i$ the equation has the form
$y'=-D y+R(t)y$, with $D=\operatorname{diag}(u_j-u_i)$ and
$R=O(t^{-2})$ analytic at infinity. Substitute
$y=e_i+\int e^{-ts}b(s)\,ds$ and solve
\[
 (D-s)b(s)=\widehat R(s)e_i+(\widehat R*b)(s),
 \qquad \widehat{t^{-a}}=s^{a-1}/(a-1)! .
\]
Use an open sector of rays around $-\theta-\pi/2$ avoiding
nonzero differences. The pole at zero is removable in the equation
for $b$ since $\widehat R(s)=O(|s|e^{C|s|})$. On a smaller closed
sector the inverse is bounded by $C'/|s|$ and convolution is a
contraction in the norm $\sup e^{-L'|s|}\|b(s)\|$ for large $L'$,
by $|s-v|\le |s|$ along the integration segment. Solve first on
a small disk by the same bound and patch. Laplace integration
gives the required normalized columns on a sector containing
both $\theta$ and $\theta+\pi$ in its interior. Equation~\eqref{rr}
on these rays gives zero below the diagonal and one on it.
Indeed for indices $i>j$ the exponential in the pairing has
modulus $\exp(s\re(e^{i\theta}(u_i-u_j)))$, which tends to zero.
On the diagonal the limit is the ordinary eigenvector norm, since
every positive coefficient in the metric tends to zero.
The columns span the prefixes by growth and dimension. In using
\eqref{rr} on completed classes the pairing is extended bilinearly
over $B_m$, since the coefficient involution is trivial. Successive
orthogonality against the preceding columns and normalization give
uniqueness, since $a^2=1$ in $B_m$ forces $a=\pm1$.

At a simple crossing only one prefix changes. One of the two
columns persists by Laplace continuation, since the ray encounters
a difference pointing in only one of the two orientations.
More explicitly the possible poles for column $i$ are $u_j-u_i$,
and the opposite difference lies on the opposite ray. For the
unaffected column the two Laplace contours deform into each other
by the exponential bound. The same holds for every other column
outside the crossing pair.
For parameter motion one may also hold parameters fixed and tilt
the ray across this wall, by local constancy on either side.
Triangularity thus gives either
\[
                (v,w)\longmapsto(w,v-[v,w]_Z w)
\]
or its inverse, up to signs. This proves the mutation rule at every
order with the same direction, including when the ordinary coefficient
vanishes. Tame points in the connected germ are joined off the
complex discriminant. A generic compact path (allowing phase changes)
crosses finitely many simple walls since the Euler values are local
coordinates. The rules are compatible with reduction in $m$.

\section{One projective step}\label{sec:step}
Take a projection $X=\PP_Y(V)\to Y$ between symplectic flags
with projection $\pi$ and homogeneous bundle $V$ of rank $r\ge2$. Lines are
subspaces. Write $p=c_1^G(\OO(1))$, $c=c_1^G(V)$, $f=r-1$,
$b=\dim Y$, $c_Y=c_1^G(TY)$. The relative anticanonical class
is $rp+c$. Use the old fundamental divisors pulled back from $Y$ and
the new fundamental divisor $H$. In the steps below $H=p+\pi^*h$
for a divisor $h$ on the base. The extra simple curve is a fiber
line and has $H$-degree one. We use the variable $q_v$ dual to $H$
and set it equal to one with logarithm zero. Equivalently one may
use $p$ as the last divisor after the corresponding monomial
change on the torus. The two horizontal logarithms then differ
by $h\log q_v$, which vanishes on our slice. Put
\[
 q_h=\eps^{c_Y}Q,\qquad
 \tau^X=\sum_d\eps^{1-d}\pi^*\tau_d,\qquad
 L=\sum H_i\log Q_i ,
\]
with $\eps>0$, $\tau_d$ of codimension $d$ and divisors in $L$.
Here and below $Q$ is small and nonzero in each coordinate, and
bulk coordinates are sufficiently small. Use a generic small
positive $\theta$ and write
\[
 W=\{j\in\ZZ:|\theta+2\pi j/r|<\pi\},\quad
 I_r=-W,\qquad \ell_j=2\pi i j/r,\quad \lambda_j=e^{\ell_j},
 \qquad L_j=L-\ell_j c .
\]
Here $\eps^{c_Y}Q$ means that a base degree $\beta$ acquires
$\eps^{c_Y\cdot\beta}$. There is no purely equivariant term in a
divisor of $Y$. If $r=2a$ then $I_r=[1-a,a]\cap\ZZ$ and if
$r=2a+1$ then $I_r=[-a,a]\cap\ZZ$. For a point base omit the
horizontal variables and take the singleton index $1$.

\begin{proposition}\label{step}
Choose data so all base points $(L_j,\tau)$ are tame and the
ray separates their heights within each point, and separates
the $r\lambda_j$. For small positive $\eps$ the total point is
tame. Its successive prefix spaces are the spans of the list
\[
       \OO(-j)\otimes\pi^* C_j
\]
in decreasing order of $\re(e^{i\theta} r\lambda_j)$, keeping
each base list $C_j$ of normalized indices at $(L_j,\tau)$ in
its ray order. The assertion holds modulo every $B_{>m}$.
\end{proposition}
Tameness here is ordinary. Simultaneous choices exist since each
translation is an invertible phase change of the small torus and
there are finitely many open dense conditions. The ray can be
perturbed after choosing the points.

\subsection{The leading horizontal product}
For a filtration of small quantum cohomology associated with
a full flag projection with irreducible fiber compare \cite[Theorem 1.2]{LL}. We need a leading
product with arbitrary base insertions. Use the lifts $h_i p^a$, $0\le a\le f$, and let $K_Y$ count
$d_i$ alone. First work before the $[t]$ substitution. Transport
the product by $D=\eps^{K_Y+K_B}$, applying $D^{-1}$ to both
arguments and $D$ to the result.

\begin{lemma}\label{leading}
This product is analytic at zero. At zero it splits by
$p=\lambda_j$ as the sum of the equivariant base products
at $(L_j,\tau)$.
\end{lemma}
\begin{proof}
Consider two inputs with base codimensions $a,k$, output base
codimension $o$ including coefficient degree, and $l$ extra
insertions of base degrees $d_\nu$. For projected degree $\beta$
the exponent is
\[
           c_Y\cdot\beta+l-\sum_\nu d_\nu+o-a-k .
\]
To see nonnegativity, extract the desired output power of $p$
by pairing with its relative cup dual, defined by the projective
bundle formula. Push the two fiber factors and this dual at their
three marks to $\overline M_{0,3+l}(Y,\beta)$, stabilizing.
The exponent is precisely the codimension of this pushforward
by the dimension formula and the projection formula for the base
evaluations. In fact for input powers $i,j$, desired output
power $k'$ and total curve class $\alpha$ over $\beta$, the three
fiber conditions have total degree $i+j+f-k'$, and stabilization
has relative virtual dimension $f+(rp+c)\cdot\alpha$. Their
difference equals the displayed exponent. Negative codimension vanishes also equivariantly.
At equality the pushforward is a scalar on each component, computed
nonequivariantly over the general map. In the dual only the pure
fiber term can contribute, since a positive base factor leaves a
pushforward of negative codimension. This argument uses convexity
for the dimensions and the smaller boundary dimension
\cite[Theorems 2 and 3]{FP}.

For convergence at vertical variable one, first use a fixed small
homogeneity scaling of all Novikov variables by anticanonical
weights and of bulk variables by $1-$codimension. This takes a
sufficiently small unscaled horizontal and bulk polydisc inside
large-radius convergence. Explicitly scale by a constant $0<\rho<1$,
sending $q^\alpha$ to $\rho^{c_1(X)\cdot\alpha}q^\alpha$ and a
bulk coordinate of codimension $d'$ to $\rho^{1-d'}$ times itself.
For fixed input and output degrees, the exponent of $\rho$ in
each term including the bulk factors is input degree minus output
degree, with coefficient degree counted in the output. At a fixed coefficient order the grading
introduces only bounded constant factors for this fixed scaling.
Every surviving term for $|\eps|\le1$ is then bounded by the
unscaled absolute majorant. The same proof works in a full chart
with extra fiber insertions scaled by their base degrees (include
their fiber parts in the pushforward). Thus these charts for
$\eps\ne0$ are connected to the original germ.

At equality multiplication by a pure fiber lift acts just by
fiber quantum multiplication. Indeed except for $\beta=0,l=0$,
forget its mark after projecting to the base. The remaining base
evaluations factor through this smaller moduli space, and the
codimension of the pushforward there drops by one. For
$\beta=0,l=0$ use the associated family of fiber maps.
Hence $p^r=1$ at leading order by the quantum product of projective
space. Multiplying a base vector by $p^a$ gives its displayed
lift in the product module. Associativity reduces everything
to two pure base inputs. For $\beta=0$ these give cup product by
the unit axiom. For $\beta\ne0$ only one fiber condition remains,
at the output. We compute its class.

Fix a general smooth-source map $g:\PP^1\to Y$ in any component.
Write $g^*V=\bigoplus_i\OO(a_i)$ with $a_1\ge\cdots\ge a_r$.
Then $a_1-a_r\le1$. Indeed the splitting is constant on a dense
open by semicontinuity. Lifting by a highest summand gives maps
of fixed degree to $X$ over that open, since base degrees and the
relative line degree determine the class. For these degrees the
two smooth-source Hom schemes are smooth by global generation of
the tangent bundles. By generic smoothness and omission of
nondominant components the differential is onto at every lift
over general $g$. The tangent sequence and convexity give
\[
          H^1\left(\PP^1,\bigoplus_{i>1}\OO(a_i-a_1)\right)=0 .
\]
This proves the assertion, also when there are ties.

After twisting, write the bundle as
$\OO(1)^h\oplus\OO^{r-h}$ with $0\le h<r$ and
$h\equiv c\cdot\beta\bmod r$. Put $s=h$ for $h>0$ and $s=r$
otherwise. The highest lines are parametrized by $\PP^{s-1}$.
For this degree the relative dimension is $s-1$ by the relative
tangent sequence. Any lower line degree or added vertical degree
increases this expected dimension by a positive multiple of $r$,
too large for one fiber condition. At minimal degree there are no
vertical bubbles, and evaluation is a linear embedding of that
projective space into the specified fiber. Equivalently, the
boundary over a general base map has smaller dimension and makes
no contribution to a general complementary condition. The general
marked source is rigidified by the first three marks and the
highest lines are regular by the same $H^1$ calculation. Thus the
class at the output is $p^{r-s}$. It is the same on every
component. At $p=\lambda_j$ this is
$\lambda_j^{-c\cdot\beta}$, exactly the multiplier for the
logarithm $L_j$. This proves the lemma.
\end{proof}

\subsection{The vertical calculation}
Work over $H_G^*(Y)\otimes_B B_m$, a finite graded ring, and
write $u_b$ for the roots of $V$, using the splitting principle.
We give the projective calculation to specify its angular range
and logarithm. Compare the projective-space calculation of
\cite[\S5]{GGI} and the equivariant solutions of \cite[\S4]{TV}. The vertical
quantum relation is $\prod_b(p+u_b)=q_v$. Indeed only the
degree-one correction to the top power can occur by dimension,
and its coefficient is one by the unique line through two general
points with one divisor mark. All lower powers are classical.
The vertical invariants are obtained by the associated bundle
construction over $Y$, equally after equivariant base change.

On $\PP_Y(V)$ let $p=c_1(\OO(1))$, $d=r-1$ and write $P(T)=
\sum_{a=0}^{d} P_a(T)p^a$ for the solution with
\[
 T\partial_T P=-r(p\star_{T^r})P,\qquad
 P\big|_{\text{initial}}=T^{-rp}\prod_{b=1}^r\Gamma(1+p+u_b).
\]
We claim that for every $0\le a\le d$,
\begin{equation}\label{eq:grass-sector}
 (2\pi)^{-d/2}T^{a-d/2-c}e^{rT}P_a(T)
      =r^{-1/2}+O(|T|^{-1}),\qquad |\arg T|<\pi+\pi/r
\end{equation}
on closed subsectors of the lifted sector. In particular this statement
also applies to the boundary of the half-plane of decay.

Here are details of the initial estimate on the positive axis.
The projective relation is $\prod_b(p+u_b)=T^r$ in the vertical
product. Let $g$ be the fiber integral of $P$ and
$D=-T\partial_T/r$. For $0\le a\le d$ the rows $D^a g$ equal the
fiber integrals of $p^a P$ by the Frobenius property and the classical
powers up to $d$. Thus $\prod_b(D+u_b)g=T^r g$ and
\[
 g(T)=\frac1{2\pi i}\int_{\re s=1/2}
             \prod_b\Gamma(s+u_b)T^{-rs}\,ds .
\]
Indeed a unit contour shift gives the equation. Moving the initial
line left to $\re s=-1/2$ yields the integral around the small roots
$-u_b$ of
$\prod_b\Gamma(1+s+u_b)T^{-rs}/\prod_b(s+u_b)$ with measure
$ds/(2\pi i)$. These residues give exactly the required initial
projective pushforward, by interpolation. The remainder and its first
$d$ logarithmic derivatives vanish to positive order. The rows recover
$P$ by triangular inversion, and the nilpotent residue determines it
from this initial term. The calculation is valid first under the
integral for small complex roots, then in symmetric Taylor coefficients.

By multiplicative Mellin convolution the same integral for $T>0$ is
\[
 T^c\int_{y_1,\ldots,y_d>0}
     e^{-T\sum_{b=1}^r y_b}\prod_{b=1}^r y_b^{u_b}
     \prod_{b=1}^d\frac{dy_b}{y_b},\qquad
                 y_r=(y_1\cdots y_d)^{-1}.
\]
In logarithmic coordinates the phase has a unique minimum $r$ at
zero, with Hessian determinant $r$, and grows exponentially at
infinity. Laplace expansion gives
$D^a g=(2\pi)^{d/2}r^{-1/2}T^{c-d/2+a}e^{-rT}(1+O(T^{-1}))$.
After extracting $T^c$ the error is uniform for small complex roots,
hence for the required Taylor coefficients by Cauchy estimates.
The row for $D^a g$ is $P_{d-a}$ plus a combination of $P_b$ with
$b>d-a$. This proves \eqref{eq:grass-sector} on the positive axis.

To enlarge the sector, use the differential equation over the
finite-dimensional coefficient algebra. Put
$y_a=(2\pi)^{-d/2}T^{a-d/2-c} P_a$. If $C$ is the cyclic shift
$e_a\mapsto e_{a+1\bmod r}$, then
\[
 y'=\left(-rC+\frac{B}{T}+O(T^{-2})\right)y,\qquad
 B=\operatorname{diag}(a-d/2-c)_{a=0}^d+rc\,e_d e_d^{\mathsf T}.
\]
In fact the last column of multiplication by $p$ uses
$p^r=T^r-cp^d-\cdots$. In a Fourier basis the diagonal of $B$
is zero because its trace is zero. A change $I+K/T$ then removes
the entire $1/T$ term, by division by distinct eigenvalue
differences. After multiplication by $e^{rT}$ the new vector $v$
satisfies
\[
 v'=(A+R(T))v,\qquad A=\operatorname{diag}_{\zeta^r=1}r(1-\zeta),
                \qquad R=O(T^{-2}).
\]
Choose the first Fourier vector to be $r^{-1/2}\sum_a e_a$, so the
limit on the positive axis is the first coordinate vector $v_0$.

For $|\eta|<\pi/r$ every nonzero diagonal entry of $e^{i\eta}A$
has positive real part. Integrate to infinity along
$w=T+s e^{i\eta}$ by solving
\[
 v(T)=v_0-\int_T^{T+e^{i\eta}\infty}
             e^{A(T-w)}R(w)v(w)\,dw .
\]
On $|\arg T-\eta|\le\pi-\delta$ one has
$|T+s e^{i\eta}|\ge C_\delta(|T|+s)$ and the exponential kernel is
bounded. The iterated integrals converge normally for large $|T|$,
since their bounds are $(C'_\delta/|T|)^n/n!$ by ordering the $n$
integration variables. They define a holomorphic solution there
equal to $v_0+O(1/|T|)$. Differentiation along the path gives the
equation. For $\eta=0$ it agrees with the positive-axis solution by
uniqueness of the bounded solution with that limit, from the same
integral equation. For any other allowed $\eta$, the solution for
$\eta=0$ already has this limit on the ray of angle $\eta$.
Uniqueness there identifies the two solutions on their common lift.
Taking the union and using finite covers of closed subsectors proves
\eqref{eq:grass-sector}. This continuation uses bounds in the
coefficient algebra, so it retains all nilpotent root terms.

Return to $f=r-1$. In the vertical part of \eqref{cal} remove
the total base grading, including coefficient grading. For
$\OO(-j)$ the result is
\[
 W_j(t)=(2\pi)^{-f/2}\sum_{a=0}^f
 t^{a-f/2-c} P_a(e^{\ell_j}t)p^a .
\]
Indeed the divisor equation and homogeneity replace the vertical
variable by $t^r$ at inverse variable one. The initial twist
$e^{-2\pi i j p}$ is exactly the logarithm change in $T^{-rp}$,
and $t^{-c}$ comes from the relative anticanonical class.
The initial Gamma factor is the relative Euler sequence product
in the calculation above. Consequently
\begin{equation}\label{vertical}
 e^{r\lambda_j t}W_j(t)=e^{\ell_j c}
       \big(\psi_j+O(|t|^{-1})\big),\qquad
 \psi_j=r^{-1/2}\sum_{a=0}^f e^{(f/2-a)\ell_j}p^a .
\end{equation}
The $\psi_j$ are eigenvectors of cyclic multiplication by $p$
with eigenvalues $\lambda_j$, orthonormal for the ordinary
fiber metric. The multiplier in \eqref{vertical} uses the
actual lift of the phase.

\subsection{Separating whole groups}
At zero horizontal variables and zero bulk, multiplication by
$c_1(X)$ is triangular by base degree with the ordinary fiber
operator on the diagonal. Make cuts between projected fiber
values $U_j=r\lambda_j$. For small positive horizontal variables
$q_h=\delta^{c_Y}$ the corresponding flat prefix is constant as
$\delta\downarrow0$. For an index in it, apply local holomorphic
annihilators of the growth space at fixed $t$ to \eqref{cal}.
The result is polynomial in $\log\delta$ with analytic
coefficients. Indeed the horizontal radial equation has classical
cup residue by the divisor axiom. The log-free matrix extends
invertibly by the nilpotent recursion of Section~\ref{sec:analytic}, with initial
matrix the vertical one by the vertical divisor equation. In the $H$ coordinate the extra
cup operator $h$ commutes with the vertical transport. Its exponential
cancels the $h$ part of the classical logarithm, so the log-free
matrix is precisely the one computed with $p$. Each
coefficient vanishes, by taking the lowest Taylor order.
In particular the log-free boundary column lies in the boundary
growth space.

This last space is known exactly. The image of
$\OO(-j)\pi^*v$ under the log-free boundary matrix is, with
$\mu_Y=K_Y-b/2$ and base grading acting on all coefficients in
the following parentheses,
\[
 (2\pi)^{-b/2} t^{-K_B}t^{\mu_Y+K_B}
 \left(e^{-c_Y\log t}\widehat\Gamma_G(TY)\Ch(v)\, W_j(t)\right).
\]
Vertical transport is base-linear by the projection formula.
Thus \eqref{vertical} puts all copies above a cut in its growth
space, since polynomial and logarithmic factors do not affect
the cut. By the projective basis their joint dimension is
exactly its dimension. Invertibility of the log-free matrix now
identifies the constant interior prefix as the same direct sum
of copies in the framing. The identification extends to the scaled
data of Proposition~\ref{step} by local constancy. Indeed for
fixed small $\eps$ start with small positive $Q$, then move its
logarithms and the bulk in the scaled chart. Lemma~\ref{leading}
keeps the ordinary spectrum near the same fiber groups along
this path. This argument applies to each lifted logarithm.

\subsection{Inside a group}
Put $x=\eps t$, and for a completed base class $v$ define
\[
 Z_{\eps,v}(x)=
  e^{U_j x/\eps}\eps^{\mu_Y}y^X_{\OO(-j)\pi^*v}(x/\eps).
\]
Here $\mu_Y$ does \emph{not} count $B$-degree. We claim
\begin{equation}\label{compact}
 Z_{\eps,v}(x)\ \longrightarrow\
       y_v^Y(L_j,\tau,x)\otimes\psi_j
\end{equation}
locally uniformly on an open sector about the chosen ray, where $x$
is the inverse variable on the base. The distinction between the two
gradings matters here. For a matrix $M$,
\[
 \eps^{K_Y}M_{[x/\eps]}\eps^{-K_Y}=(DMD^{-1})_{[x]}
\]
for $B_m$-linear $M$. Thus the scaled parameter equations use
exactly Lemma~\ref{leading} with coefficient substitution $[x]$.

First vary the horizontal variables by $u^{c_Y}$ at zero bulk.
The $u\partial_u$ matrix is $-x$ times scaled multiplication
by $c_Y$ with that substitution. The residue is
$-x(c_Y\cup)_{[x]}$ on the base, identical for every $\eps$.
Factoring the residue exponential on the right gives a normalized
analytic matrix converging to the limiting one. Indeed the order
$n>0$ recursion inverts $n$ minus the adjoint of the nilpotent
residue, with norm at most $C/n$ on compact $x$ sets. A common
convergent majorant follows by bounding the positive coefficients
by a geometric series and integrating its scalar regular recursion.
Ordinary continuous dependence suffices beyond the initial disk.

Before this transport the log-free initial column for $Z_{\eps,v}$
is
\[
 (2\pi)^{-b/2}x^{-K_B}x^{\mu_Y+K_B}
 \left(e^{-c_Y\log x-L}\widehat\Gamma_G(TY)\Ch(v)\,
                      e^{U_j t} W_j(t)\right).
\]
This follows from the boundary formula with the horizontal
logarithm added and $\log t+\log\eps=\log x$.
By \eqref{vertical} the base logarithm becomes $L_j$.
On this summand the limiting transport is exactly base transport
by Lemma~\ref{leading}. Along each further base bulk coordinate
the equation likewise uses $-x$ times the corresponding scaled
multiplication. This proves \eqref{compact}, also after one
$x$ derivative by holomorphy.

For clarity, let $\mathcal A^\eps(x)$ be $D(E_X\star)D^{-1}$
with substitution $[x]$, and $P_j$ the fixed projector to $\psi_j$.
Lemma~\ref{leading} and the expression for $E_X$ give
\[
 \mathcal A^\eps(x)=1\otimes(rp\star_F)+
                    \eps A_1(x)+O(\eps^2),\qquad
 Z'=\left(-\frac{\mathcal A^\eps(x)-U_j}{\eps}
                      +\frac{\mu_X}{x}\right)Z .
\]
The expansions are uniform for $|x|\ge1$ at each truncation.
Here $rp\star_F$ is the ordinary cyclic matrix times $r$.
Apply $P_j$ and pass to the limit using \eqref{compact}.
The pole is killed identically, the compressed grading is
$\mu_Y$ since the fiber diagonal grading averages to zero,
and the limits span the summand. Therefore
\[
               P_j A_1(x)P_j=A_Y(x)
\]
in its base identification. Taking the ordinary part proves
tameness and the stated group and internal orders for small $\eps$
by ordinary simple spectral perturbation.

\paragraph{Uniformity on the tail.}
The preceding compact limit does not control growth at infinity.
For an internal cut, all earlier whole copies are already in the
prefix and all later ones excluded, by the whole-group comparison.
Thus subtract the earlier copies. The remaining subspace consists
of indices $\OO(-j)\pi^*v$ with $v$ in a fixed submodule independent
of small positive $\eps$, by local constancy and the internal
order just proved. We must show that their limits in
\eqref{compact} satisfy the base cut.

Write $x=e^{i\theta}s$. Use a constant basis diagonalizing the
ordinary part of the scaled generator. This basis and its inverse
are bounded uniformly and converge as $\eps\to0$. Indeed first
use the analytic group projectors, then diagonalize each group
after subtracting its scalar and dividing by $\eps$, with simple
limit as proved above. Tensor with any fixed basis of $B_m$.
All remaining terms have norm $O(1/s)$ uniformly for $s\ge1$.
For the coefficient terms this follows because the order-zero
matrix in $\eps$ has no positive $B$-degree and substitution
on every positive degree gives at least $s^{-2}$.

For this paragraph use growth rates, the negatives of the
heights, after centering and division by $\eps$. In the centered
equation choose a growth cut $a$ and margin
$\gamma>0$ so the earlier diagonal real parts are $\le a-3\gamma$
and later ones $\ge a+3\gamma$, for all small $\eps$.
The outside groups have gaps of order $1/\eps$. Write $S,F$
for the norms of the earlier and later components. For $s\ge s_0$
large the cone $F\ge S$ is forward invariant, since at equality
the derivative of $F^2-S^2$ is positive for a nonzero solution.
In it $F'\ge(a+2\gamma)F$ by the same norm bound.
Thus a solution of growth $O(e^{as})$ must have $F\le S$
throughout that tail. Passing to \eqref{compact} gives the
inequality for the base limit there. In fact the limiting
diagonalizing basis is the direct sum of the base eigenbases
tensored with the $\psi_i$, so the limit has zero external components. In the base equation this
implies $S'\le(a-2\gamma)S$ by increasing $s_0$ if necessary,
so the limit belongs to the required base prefix. Equality follows
from dimension over $\CC$, completing Proposition~\ref{step}.

\section{Projective induction and descent of classes}\label{sec:proof}
For one projective step, start with $\OO(-j)\pi^* C_j$ in
increasing line exponent. This list is upper unitriangular over
the completed ring by relative line cohomology and \eqref{rr}.
Reorder the raw entries to the order of Proposition~\ref{step}
by repeatedly bringing the next selected entry to the left by
right mutations. The prefix spans are those of the raw reordered
list. Indeed every unselected entry differs from its original by
earlier selected columns after each selection. Hence uniqueness
identifies the mutated list with the actual indices. Different
translated markings on the base are connected by mutations, along
paths including the prescribed logarithms. Thus the raw consecutive
list can also be obtained by independent internal words from any
one base marking repeated in every copy.

Start at a point and build the complete flag, choosing the next
line in $U^\perp/U$. All the operations just described are
mutations of classes with coefficients in $A$ once the starting
list is algebraic. In particular \emph{one finite word} on the
ordinary parameter path gives the answer to every coefficient
order. The word records the actual crossings even when the
numerical action is trivial up to exchange. The same holds on
transport to any other tame point. On objects the equivariant
evaluation and coevaluation cones realize these mutations,
since duality fixes $A$. Forgetting equivariance gives the
ordinary full exceptional collection.

Conversely suppose the assertion of algebraicity holds upstairs.
Undo selection at the special parameters. The entries of
each raw block are now algebraic upstairs, because the inverse
operations still use $A$. The interval contains zero, so apply
$R\pi_*$ to the untwisted block. This gives algebraic classes
downstairs with exactly the required completed images. Indeed
the completed map is the extension of pushforward by linearity
and $R\pi_*\pi^*=1$. Transport as before. For any algebraic
class on the base its expansion in the resulting completed basis
has coefficients in $A$ by triangular Euler pairing. The equality
of the expansion holds already before completion by injectivity.
This also proves independence.

For an arbitrary partial flag, fill a gap between subspaces of
dimensions $a<b'$ by choosing the next line in $U_{b'}/U_a$.
After all such gaps, use $U^\perp/U$ on the tail. All intermediate
spaces are homogeneous symplectic flags. Descending this tower
proves the assertion for every quotient. Applying the consecutive
list comparison back up the same tower proves the final orbit
statement. For $F_k$ the upward construction already stops after the
$k$th step and the even intervals are exactly \eqref{tower}.
This proves Theorem~\ref{main}.

\section{Consecutive Grassmannians}
Put $Y_i=\IG(i,2n)$, let $U_i$ denote the tautological bundle
and let $C_i$ be any of the equivariant markings in
Theorem~\ref{main} on $Y_i$. On $X=\operatorname{IFl}(k-1,k;2n)$
write $p_-,p_+$ for the projections to $Y_{k-1},Y_k$ and
$D=U_k/U_{k-1}$ for the middle line. All bundles in the
next formula are pulled back where necessary.

\begin{corollary}\label{adjacent}
For $2\le k\le n$ put $s=2(n-k+1)$. The following lists are
in one mutation orbit over $A$ on $X$.
\[
 \big(D^{-a}p_-^* C_{k-1}\big)_{a\in I_s}
       \quad\sim\quad
 \big(D^a p_+^* C_k\big)_{a\in I_k}.
\]
Here exponents increase on each side. If the ordinary $C_{k-1}$
is realized by a full exceptional collection then the whole list
on the right is realized on $X$ by one as well.
\end{corollary}
\begin{proof}
Over $Y_{k-1}$ the flag chooses a line $D$ in
$U_{k-1}^\perp/U_{k-1}$ of rank $s$. Over $Y_k$ it chooses a
hyperplane, equivalently a line $D^\vee$ in $U_k^\vee$ of rank
$k$. The two relative positive generators are inverse to each other.
The consecutive-list comparison in the proof above applies on
both sides, and the two tame chambers are connected on $X$.
Specializing to dimensions, the left list is realized by the
projective formula under the hypothesis, and one may perform the
word on objects.
\end{proof}

Thus induction on $k$ for the categorical statement needs only
a single projective cancellation at each stage. This is a
reduction assuming the preceding case. The unconditional refinement
in Theorem~\ref{main} can be larger.

The two lists in Corollary~\ref{adjacent} provide a concrete
form of the remaining cancellation problem. One would need to
realize the untwisted block by pullbacks that generate
$p_+^*\Db(\mathrm{Coh}\,Y_k)$. Equality of spans in $K$-theory
alone gives no such construction.

\section{Reordering the reference collection}\label{sec:reorder}
We now work on $F=F_n$. Write $E(f,g)=[f,g]_F$ and use
a star for duality. Denote the reference classes by $X_w$.
Use the negative Borel convention of \cite[\S2.5]{SVK}, so
the product $x_1\cdots x_i$ has weight $\omega_i$, the $i$th
fundamental weight. We use $P=\PP^{2n-1}$ for the first
projective space in this part.

Identify $K_G(F)=M=\Z[x_1^{\pm1},\ldots,x_n^{\pm1}]$.
Let $A=R(G)=M^{W}$, for the signed permutation group $W$. Duality
inverts each variable and fixes $A$ pointwise. Write $s_i$ for the
adjacent transpositions and $s_n$ for the last sign change. Put
\[
 \lambda_w=\sum_{s_iw<w}\omega_i,\qquad e_w=w^{-1}\lambda_w,
 \qquad h(w)=\|e_w\|_1=\sum_{s_iw<w}i .
\]
We use the two characters
$T_w=[P(-e_w)^*]$, $Q_w=[Q(e_w)]$ of \cite{SVK}.
Call an enumeration permissible if
$E(T_i,Q_j)=0$ for $i$ before $j$. Here and below numerical
subscripts in a chosen enumeration denote slots. The original increasing
enumeration is permissible and $E(T_i,Q_i)=1$ by \cite[Theorem 7.6]{SVK}.

\begin{lemma}\label{cut}
For any permissible enumeration there is a unique basis $V_i$
with $V_i=T_i$ modulo earlier $T$'s and $E(V_i,V_j)=0$ for $i<j$.
It has $E(V_i,V_i)=1$ and $V_i=Q_i$ modulo later $Q$'s.
For the original enumeration it is $X_i$. Reversing an enumeration
gives the exceptional order. Any two resulting exceptional lists
are connected by mutations over $A$.
\end{lemma}
\begin{proof}
In fixed slots all mixed choices of $T_i,Q_i$ have the same
determinant. Indeed each is a basis by \cite[Remark 9.25]{SVK}.
In the Steinberg basis each is unitriangular in the antipodal
excellent order. The distinguished term is $e^{e_i}$ once, and the
remaining weights are strictly earlier, by the weight orders of
\cite[Sections 3 and 11]{SVK}. Apply Lemma 11.2 there with the
Steinberg basis to these terms.

Pair all $T$'s against the list with $T$ through slot $k$ and $Q$
afterwards. Its pairing determinant is the same as against all $Q$'s,
hence one. Its upper right rectangle is zero, and the lower right
square is unit lower triangular. Thus every $T$-prefix Gram
determinant is one. Successive elimination gives the claimed
normalization. Since $E(T_j,V_i)=0$ for $j<i$ and $E(T_i,V_i)=1$,
expansion against the triangular cross pairing gives the $Q$ assertion.
For the initial order, triangle (25) of \cite[\S10]{SVK}
puts the cone of $T_i\to X_i$ in the subcategory generated by the
earlier $P(-e_j)^*$ with $G$-module factors. Its pairing
against $Q_j$, $j\ge i$, vanishes by the derived vanishing in
\cite[Theorem 7.6]{SVK}, which persists under taking direct summands.
The triangular cross pairing thus puts $X_i-T_i$ in the earlier
$T$-span. Theorem 13.1 there gives the required orthogonality
of the $X$'s. Ordinary vanishing is vanishing of the whole
cohomology representation.

The permissible orders are linear extensions of the constraints from
nonzero off-diagonal cross pairings. Bring the next desired slot
leftward across incomparable slots. For one swap the old normalized
pair in enumeration order is $u,v$ with $E(u,v)=0$, $E(v,u)=c$.
The new first vector is $v+a u$, since the earlier prefix is fixed
and its orthogonal projection is unique. Norm one gives
$a(a+c)=0$ in the domain $A$. Thus $a=0$ or $-c$. The second
vector is obtained by correcting $u$ against the first. Later
vectors are unchanged since their preceding span is unchanged.
In reversed order these are precisely the two possible mutations.
\end{proof}

Filter $M$ by the largest $\ell^1$ norm in the weight support,
write $M_{\le d}$ for a filtered piece, and give $A$ the induced
filtration. Negative pieces vanish and $A_{\le0}=\Z$.
\begin{lemma}\label{filter}
In every permissible order
\[
 M_{\le d}=\bigoplus_i A_{\le d-h(i)}V_i .
\]
\end{lemma}
\begin{proof}
First take any mixed choice of $T$ and $Q$. Its column at $i$
has degree at most $h(i)$ by the weight polytope bound.
For the inverse statement track coefficients in
\cite[Propositions 9.22--9.23, Remark 9.24 and Lemma 11.2]{SVK}.
Induct in the antipodal excellent order. At a Steinberg weight
subtract the chosen column. Its remaining weights are earlier
and of no greater absolute degree. For a non-Steinberg weight
$w\varpi$ with $\varpi$ dominant take the fundamental weight
$\omega_j$ in that argument. In
$e^{w(\varpi-\omega_j)}[\nabla_{\omega_j}]$ the desired weight
occurs once and all others are earlier. Their absolute degrees are
at most $\|\varpi-\omega_j\|_1+j=\|\varpi\|_1$ by dominance
and convexity. The single weight before tensoring is shorter and
the coefficient $[\nabla_{\omega_j}]$ costs at most $j$.
This proves the inverse bound over $A$.

The coefficient of $V_i$ in any element is exactly the coefficient
at $Q_i$ in the mixed list with $T$ strictly before $i$ and $Q$
from $i$ onward, by Lemma~\ref{cut}. This gives the inverse bound
for $V$. Apply it to $T_i$ and subtract earlier $V$ terms
inductively to get $V_i\in M_{\le h(i)}$ as well.
\end{proof}

\section{Ordering by the fiber Weyl group}
Let $L$ denote the symplectic group on coordinates $2,\ldots,n$,
with Weyl group $W_L$ and longest element $l$. Write $w=a u$ for
the length-additive factorization with $a$ minimal in $wW_L$,
$u\in W_L$. Thus $a$ retains the first signed letter and sorts the
remaining absolute values increasingly, all positive. We first order
by $u$ in the original increasing enumeration of $W_L$, retaining
the old order within each group. Call this the fiber order.
There are $2n$ entries per group.

Write $D_i f=(f-e^{-\alpha_i}s_i f)/(1-e^{-\alpha_i})$
and $\bar D_i=D_i-1$, and use products along reduced words.
The character identities we need are
\begin{equation}\label{dem}
 T_w^*=D_{w^{-1}w_0}e^{\lambda_w},\qquad
 Q_w=\bar D_{w^{-1}}e^{\lambda_w}.
\end{equation}
Indeed $w_0=-1$ and the first identity follows by applying
\cite[Definitions 3.1--3.2, Lemma 3.3 and Proposition 6.1]{SVK}.
In detail, induction to a minimal parabolic in Euler characteristic
is $D_i$ by line bundle cohomology on $\PP^1$. The functors along
a reduced word compute the Schubert character on a dominant line. Indeed,
at each step the intermediate module has a relative Schubert
filtration and is acyclic for the next functor by Proposition 6.1
there. This also gives the braid identities on dominant monomials,
hence on the entire Laurent ring. Indeed each operator is a finite
linear combination of Weyl substitutions over the fraction field.
Evaluating on the first $|W|$ nonnegative multiples of a strictly
dominant weight gives an invertible Vandermonde matrix. Idempotence
is immediate from the formula. The same argument in a Levi
subgroup identifies the longest operator with relative pullback
after pushforward (or use that each minimal projection factors
the full projection and the longest operator has invariant image). For the second, for dominant $\lambda$
one has $D_y e^\lambda=\sum_{z\le y}\bar D_z e^\lambda$.
To see the operator identity, multiply on the left by $D_i$ at
an ascent. Terms with a left descent die, and each other term
gives the two members of its $s_i$ pair, exactly the enlarged
Bruhat interval by the subword criterion. Nonminimal representatives
for the stabilizer give zero on $e^\lambda$ by a final descent
in the stabilizer. By \cite[Proposition 6.1]{SVK}, the same sum
over minimal representatives gives the Demazure character with
summands $[Q(z\lambda)]$, one for each distinct extremal weight.
Induct on the interval and use minimality of $w^{-1}$ for
$\lambda_w$, which follows from its right descents.

\begin{lemma}\label{fiber}
The fiber order is permissible. Let $V^L_u$ be the original
normalized basis for $L$, extended to the Laurent ring $M$.
In fiber order the normalized full columns have the form
\[
 V_{a u}=g_{a,u}V^L_u,\qquad
 g_{a,u}\in B'=\Z[x_1^{\pm1}]\otimes R(L)=M^{W_L}.
\]
For each $u$ the coefficients form an $A$-basis of $B'$ with
unit lower triangular Gram matrix for the projective Euler pairing.
\end{lemma}
\begin{proof}
The key cancellation in the zero Hecke algebra is
\[
 D_{l u}\bar D_{v^{-1}}=0\quad\text{unless } v\le u
 \qquad(u,v\in W_L).
\]
Write $v=v's_i$ reduced. If $u$ has an ascent at $i$, the
first factor absorbs $D_i$ and the difference is zero. Otherwise
the first step gives $D_{l u s_i}-D_{l u}$. Induction requires
$v'\le us_i$ or $v'\le u$. In either case $v's_i\le u$ by
the lifting property, since $v'$ has an ascent and $u$ a descent.

The relative pushforward is $D_l$, and $D_i$ for $s_i\in W_L$
is self-adjoint for $(f,g)\mapsto D_l(fg)$ by the projection
formula for the minimal parabolic. By \eqref{dem}, $T_{a u}^*$
lies in the image of $D_{u^{-1}l}$, since
\[
 (a u)^{-1}w_0=(u^{-1}l)(l a^{-1}w_0)
\]
is reduced by length additivity. Similarly $Q_{b v}$ lies in the
image of $\bar D_{v^{-1}}$. Moving the first operator across the
pairing reverses its word, giving the cancellation above. Thus even
$D_l(T_{a u}^*Q_{b v})=0$ unless $v\le u$. Within one group
permissibility follows from the old order.

Pair instead against $Q^L_v$. The same cancellation and triangularity
over $B'$ give $T_{a u}\in\sum_{v\preceq u} B' V^L_v$,
where $\preceq$ denotes enumeration order. Through each whole group
this inclusion of prefix spans is equality. Indeed $B'$ is free
of rank $2n$ over $A$ by the projective bundle formula, and
the two submodules have equal rank with the smaller a direct
summand of $M$ over $A$. The quotient would be torsion inside a
free module, hence zero.

Write $E_P(b,c)=\chi_G(P,b^*c)$. On $B' V^L_u$ the full Euler
pairing is $E_P$ by relative norm one. It is perfect by the
consecutive projective basis. Earlier groups pair to zero against
$B'V^L_u$ in that order. Hence imposing orthogonality from the
earlier groups kills the entire earlier component, leaving precisely
the asserted coefficients. Equality of successive group quotients
proves they are a basis.
\end{proof}

\section{The projective calculation and induction}\label{sec:induction}
Set $x=x_1$, $K=\{1-n,\ldots,n\}$, and $S=\C^{2n}$ with its
standard symplectic action.
\begin{lemma}\label{cost}
For fixed $u$ put $\delta_a=h(a u)-h_L(u)$.
Then the $\delta_a$ are the multiset of $|k|$, $k\in K$, and
\[
 g_{a,u}=\sum_{k\in K} c_{ka}x^k,\qquad
 c_{ka}\in A_{\le\delta_a-|k|}.
\]
The inverse change of basis satisfies the reverse degree bound.
\end{lemma}
\begin{proof}
We check that $x^kV^L_v$ is a filtered $A$-basis of $M$ with
degrees $|k|+h_L(v)$. Expand first in the last $n-1$ variables
by Lemma~\ref{filter}. To reduce the coefficients, write
$t_i=x_i+x_i^{-1}$ and $b_j$ for the elementary symmetric functions
of $t_2,\ldots,t_n$. The induced filtration on $R(L)$ is the
polynomial filtration giving $b_j$ degree $j$. Indeed the highest
ordinary degree of a polynomial in the $t_i$ survives substitution
by taking all positive exponents in that degree. The fundamental
theorem of symmetric polynomials respects this grading.
Use $b_j=e_j(t_1,\ldots,t_n)-t_1 b_{j-1}$, here with $e_j$
an elementary symmetric function. This costs at most $j$.
Finally use
\[
 \sum_{i=0}^{2n}(-1)^i[\wedge^i S]\,x^{n-i}=0 .
\]
Each coefficient costs at most $\min(i,2n-i)$ by symplectic duality.
Reduce powers above $n$ by the first term and those at most $-n$
by the last. Even the replacement of $x^{-n}$ by a sum involving
$x^n$ respects the bound. This proves the inverse filtration assertion
for the product basis. The forward one is immediate.

By Lemma~\ref{filter} and the exact splitting of Lemma~\ref{fiber},
both change matrices are block diagonal in $u$, with the two
specified bounds after subtracting $h_L(u)$. A nonzero determinant
term of the forward matrix matches $|k|\le\delta_a$ and one of the
inverse matches the reverse inequality. The sums coincide, forcing
equality on every matched pair. In particular the matrices on
each equal-degree quotient are inverse integral matrices.
\end{proof}

\begin{lemma}\label{projective}
Within each group the exceptional list of the $g_{a,u}$ is
mutation-equivalent over $A$ to $(x^{1-n},\ldots,x^n)$.
\end{lemma}
\begin{proof}
Use exceptional order throughout this proof. One can order the
prefix spans of any exceptional list by any permutation of its
original vectors. Bring the next selected vector leftward by right
mutations. Unselected vectors still agree with the original ones
modulo the selected span. Thus each new prefix has the required
span, even though individual vectors may have changed.

Apply this procedure to the $g$'s by increasing $\delta$, and to
the consecutive projective list by increasing $|k|$. All complete
degree cuts coincide by Lemma~\ref{cost}. The first and last layers
have rank one. Fix $1\le k<n$. Modulo the lower span
$D=\Span_A(x^{1-k},\ldots,x^{k-1})$ the next layer has coordinates
$x^{-k},x^k$. Use the unique lifts $f_-,f_+$ in their cosets with
$E_P(f_\pm,D)=0$. Explicitly
\[
 f_-=\sum_{j=0}^{2k-1}(-1)^j[\wedge^j S]x^{-k+j},
 \qquad f_+=x^k .
\]
Indeed $E_P(x^a,x^b)=[\Sym^{b-a}S]$ for $b\ge a$ and is zero
for $-2n<b-a<0$. The exterior and symmetric generating series
are inverse after alternating signs. It follows that both norms
are one, $E_P(f_+,f_-)=0$ and
\[
 E_P(f_-,f_+)=-[\wedge^{2k}S].
\]
The last character is nonconstant. For example its weights include
a nonzero sum of two distinct positive coordinate weights together
with $k-1$ canceling pairs on other coordinates.

The first selected $g$ of this degree has lift $p f_-+q f_+$ with
$p,q\in\Z$, by Lemma~\ref{cost} and the selection procedure. Its
norm is one, so
\[
 p^2+q^2-pq[\wedge^{2k}S]=1 .
\]
Thus $pq=0$ and the first symbol is a signed coordinate vector.
Choose this coordinate first in the projective tie. This aligns
every prefix. Normalized adapted bases of an identical flag differ
only by signs, by orthogonality and the fact that the only units
of $A$ are $\pm1$. Reverse the projective sorting to finish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{orbit} for complete flags]
In rank one use the preceding projective argument with the empty
fiber. In higher rank use Lemma~\ref{cut} to pass to the fiber
order. By Lemmas~\ref{fiber} and \ref{projective} make all groups
the consecutive lists $x^kV^L_u$. By induction there is an
$R(L)$ mutation word from the relative list to the smaller tower.
Lift each adjacent mutation to an exchange of whole groups.

To verify the lift, let $f,g$ be adjacent relative vectors in
exceptional order and let $c=D_l(f^*g)\in R(L)$. In a right
exchange move the $g$ list to the front unchanged, by crossing
each of its entries through the $f$ list. The new vector from $x^k f$
equals $x^k f$ modulo $B'g$ and pairs to zero against all of $B'g$
in the first argument. It is exactly $x^k(f-cg)$, by the projection
formula, $c^*=c$ and perfection of $E_P$. For the inverse exchange
use the opposite orthogonality. This proves the lift without
specializing the Levi characters to dimensions prematurely.
The result is \eqref{tower} with $k=n$. Forgetting equivariance specializes
every move, and ordinary mutations and shifts realize these classes.
\end{proof}

\subsection*{Consecutive partial flags}
\begin{proposition}\label{partial}
Theorem~\ref{orbit} holds on
$F_k=\IFl(1,\ldots,k;2n)$, $1\le k\le n$, for the restricted
reference and the first $k$ windows of \eqref{tower}.
\end{proposition}
\begin{proof}
Here is the descent of the argument, including the determinant
issue for mixed lists. Let $H$ be the Weyl group on the last
$n-k$ coordinates, $d$ its longest element, and $I=W^H$ the
minimal representatives. On characters the pullback of pushforward
is $D_d$, a projection onto $M^H$. If $w\notin I$ choose a right
descent $s_i\in H$. Then $D_d Q_w=0$ since $\bar D_{w^{-1}}$
begins with $\bar D_i$. For $w\in I$, $T_w$ is $H$-invariant since
every such simple reflection is a left descent of $w^{-1}w_0$,
so that $D_i T_w^*=T_w^*$.

In the mixed basis consisting of $T$ on $I$ and $Q$ elsewhere
the projection therefore keeps exactly the first set and kills
the second. In particular these are bases of image and kernel.
For an arbitrary mixture on $I$, use $T_w$ or $D_dQ_w$,
completing upstairs by the same omitted $Q$'s. Projection changes
the retained columns only by kernel columns. Thus the determinant
argument of Lemma~\ref{cut} descends unchanged, and mixed
coefficients on $M^H$ are the corresponding full coefficients.
The filtration descends too, since each $D_i$ uses only the
segment between a weight and its reflection. The cross pairings
are the retained submatrix by projection. In the initial order
the retained $X$'s are invariant by \cite[Theorem 14.7]{SVK}
and give the normalization. Indeed, expand $T_w$ in the original $X$'s,
where the invariant $X$'s already span $M^H$ by triangularity
and equal rank.

For $k\ge1$ the retained letters $a u$ comprise whole fiber
groups, those with $u\in W_L^H$. The relative expansion of
$T_{a u}$ in the original $V^L$'s has only retained coefficients
by invariance and the same basis argument for $L$. Hence the
prefix equality and orthogonal splitting in Lemma~\ref{fiber}
apply to just these groups. In Lemma~\ref{cost} use the descended
filtered basis for the last $n-1$ variables. The projective
calculation is identical. Induct from the point, lifting the
relative word for the first $k-1$ stages in rank $n-1$.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{gamma}]
Take the list of Theorem~\ref{main} on $F_k$ and specialize by
dimension. The upward construction in Section~\ref{sec:proof}
and Theorem~\ref{orbit} connect it to either full collection by
ordinary mutations of classes. Apply that word to the objects,
using \cite[\S4.4 and Remark 4.6.3]{GGI}, and shift for signs.
At $m=0$ the normalization in \eqref{cal} gives precisely the
asserted asymptotic classes.
\end{proof}

\end{document}